\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.89in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A Counterexample and Correction to Selten's Theorem on Stable Demand Vectors},pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Selten's theorem on stable demand vectors]{A Counterexample and Correction to Selten's\\ Theorem on Stable Demand Vectors}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026}
\newtheorem{proposition}[theorem]{Proposition}

\IfFileExists{Selten_Stable_Demands_Lean.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Selten_Stable_Demands_Lean.zip} >>} file {Selten_Stable_Demands_Lean.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Selten_Stable_Demands_Lean.zip) /UF (Selten_Stable_Demands_Lean.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Selten_Stable_Demands_Lean.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in this PDF and is also available as a separate ZIP file.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\Rj}{\mathrel{\preceq}}
\newcommand{\Bad}{\mathrel{\prec}}
\newtheorem*{survival}{Corollary}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\begin{document}
\begin{abstract}
We disprove the forward implication of Theorem~3 in Selten's 1980 working paper on characteristic-function bargaining. An underpaid responder can accept a doomed offer and choose who rejects it. In one game stability gives a veto player the entire surplus, yet Selten's restrictions allow any strictly positive share. We characterize attainable semistable demands for deterministic responses. Even with randomized responses, four players are necessary and sufficient for failure, with exactly two minimal patterns up to relabeling. Under certain acceptance in every order, the characterization and two repairs extend to randomized responses. Under literal equation~(24), five players suffice to defeat the criterion and both repairs together. Lean~4 verifies the deterministic results and the reduced conditions for randomized responses.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\vspace*{-10pt}
\section{Who rejects the offer?}
In Selten's bargaining game the player who rejects a proposal makes the next one. An underpaid responder can reject now or accept and pass the offer to another underpaid player who will reject. This \emph{delegation of rejection} can change who proposes next while leaving the first responder's payoff unchanged.

Stability in the sense of Wulf Albers \cite{A74,A79} requires mutual dependence. If every coalition that exactly meets its members' demands and contains $i$ also contains $j$, the converse must hold. Selten uses the symmetry of unpunished provocations to deduce this symmetry of dependence.

In the proof of Lemma~5, Selten writes that the first responder “will reject the provocation” \cite[p.~34]{S}. Yet that responder can accept an offer certain to fail. This invalidates the necessity half of Lemma~5, Lemma~6 and the forward implication of Theorem~3. The converse survives.

Theorem~\ref{main} characterizes attainable demands for deterministic responses. Theorem~\ref{small} gives the two minimal patterns, and Proposition~\ref{repair} gives two repairs. Proposition~\ref{mixed} shows why the classification survives randomization even when the repairs fail in larger games.
\par\smallskip\noindent\textbf{How far can the predictions differ?}\enspace
Let a coalition be worth one if it contains $125$ or $345$, and zero otherwise, where $125$ abbreviates $\{1,2,5\}$. Player~5 is indispensable to production. The unique stable vector is $(0,0,0,0,1)$. Yet on the symmetric line segment
\[
 q(t)=\left(\frac{1-t}{2},\,\frac{1-t}{2},\,\frac{1-t}{2},\,\frac{1-t}{2},\,t\right),
 \qquad 0\le t\le1,
\]
with deterministic responses, Selten's shortness, mixedness and reciprocity conditions admit precisely $0<t\le1$. Player~5 can receive any positive fraction of the surplus. At $t=0$, reciprocity would require offering player~5 less than zero.

For $0<t<1$, player~1 can demand the entire unit in $125$ and ask player~5 first. Player~5 can safely accept and let player~2 reject, since every subsequent proposal by~2 includes both 1 and 5 at their demands. Section~\ref{examples} proves these claims.

Selten's numbering here follows the March 1980 text \cite{S}. The \emph{Handbook of Game Theory} \cite[p.~203]{BOR} repeats the stability implication. We do not assume identical wording across editions.

\newpage
\section{The bargaining game}
Let $N$ be finite. The worth $v$ is nonnegative, zero on singletons and the empty set, superadditive on disjoint coalitions, and satisfies $v(N)>0$. Selten imposes the one-stage condition $v(C)>0\Rightarrow v(N\setminus C)=0$. Monotonicity follows by superadditivity. For a vector $q$ set
\[
 q(C)=\sum_{i\in C}q_i,\qquad
 \F_i=\{C\subseteq N:i\in C,\ q(C)=v(C)\},\qquad
 \F_i^+=\{C\in\F_i:v(C)>0\}.
\]
A coalition with equality is \emph{tight}. A vector is \emph{semistable} if $q(C)\ge v(C)$ for every $C$ and each $\F_i$ is nonempty. It is \emph{stable} if, in addition, no $\F_i$ is a proper subset of another. Write $i\Rj j$ for $\F_i\subseteq\F_j$ and $i\Bad j$ for strict inclusion. Thus $i\Rj j$ means that every tight coalition containing $i$ needs $j$.

\subhead{Positions and actions}
At $y_i$, initiator $i$ passes to another player or proposes a coalition $C\ni i$ of positive worth, a nonnegative division $d$ of $v(C)$, and a first responder $j\in C\setminus\{i\}$. At $(j,S,d_C)$, the set $S$ consists of the proposer and those who have already accepted. Rejection cancels the offer and leads to $y_j$. Acceptance implements the division if $j$ is last. Otherwise $j$ chooses any member of $C\setminus(S\cup\{j\})$ to respond next. Outsiders and infinite plays earn zero. There is no discounting.

\subhead{Equilibrium and the restrictions}
Strategies depend only on the current position. Initiators may mix with finite support. We require deterministic responses, including the choice of successor. An action is optimal if it maximizes the mover's expected receipt given continuation play. A stationary equilibrium uses only optimal actions at every position \cite[eq.~(10)]{S}. Its demands are the initiators' own expected receipts $q_i$ at $y_i$.

An endpoint is effective, and an initiator position is ineffective. A responder position is effective when acceptance is prescribed there and at every responder position that can follow without rejection, over all possible orders \cite[eqs.~(22)--(25)]{S}. An action is effective if it leads to an effective position.
\begin{itemize}
\item[(S)] If any optimal action is effective, every action used is effective.
\item[(M)] Each initiator uses every optimal effective action with positive probability.
\item[(P)] If $i$ has an unpunished provocation against $j$, then $j$ has one against $i$.
\end{itemize}
A \emph{provocation} by $i$ asks $j$ first, with $d_i>q_i$ and $d_j<q_j$. It is \emph{unpunished} if continuation play pays $i$ exactly $q_i$ in expectation and includes $i$ in every possible final coalition \cite[eqs.~(26)--(28)]{S}. The other receivers may be underpaid too.

\section{What happens after rejection}
We ask which semistable vectors can occur under (S), (M) and (P). We use stationary strategies throughout. Section~\ref{random} relaxes the restriction on responses. Write \emph{quota} for a player's demand. A receiver is pending if that receiver has yet to respond, and has a deficit if offered less than quota.

\begin{lemma}\label{restart}
Fix a semistable $q$ and an equilibrium with these demands satisfying \textup{(S)} and \textup{(M)}.
\begin{enumerate}
\item A responder position is effective exactly when every pending receiver, including the current one, is offered at least quota. In that case agreement follows. Otherwise someone rejects.
\item At $y_i$ the support consists precisely of the quota offers on $\F_i^+$ with every possible first responder. In particular a restart by $i$ pays each player $h$ at most $q_h$.
\end{enumerate}
\end{lemma}
\begin{proof}
At the final receiver, rejecting pays that receiver's quota. If the offer meets it, acceptance is optimal and effective, so (S) forces acceptance. Proceed backwards. When all pending offers meet quota, every accepting action leads to agreement by induction, whichever receiver is selected. Thus (S) again forces acceptance. Conversely, on any supposed accepting path with a deficit, the last underpaid receiver on the path could have rejected and earned strictly more. This proves the first assertion.

\newpage
Each $\F_i^+$ is nonempty. The singleton inequalities give $q_i\ge0$. If $q_i>0$, any member of $\F_i$ works. If $q_i=0$, choose $m$ with $q_m>0$ since $q(N)\ge v(N)>0$. Take $D\in\F_m$ and add $i$ to $D$. Then
\[
 v(D)\le v(D\cup\{i\})\le q(D\cup\{i\})=q(D)=v(D).
\]
Every such coalition has at least two members. A quota proposal on it, with any first responder, is effective and attains the initiator's equilibrium payoff. By (M) each occurs, and by (S) every action used at initiation is effective. Such a proposal pays the initiator exactly quota and all others at least quota. Coverage $v(C)\le q(C)$ forces equality for everyone. Passing is ineffective.
\end{proof}

\subhead{A guaranteed direction}
Suppose $i\Rj j$ with $i\ne j$. Then $q_i>0$, since otherwise $\{i\}\in\F_i$. In a tight coalition containing $i$, let $j$ take $i$'s quota and ask $i$ first. If $i$ accepts, everybody else accepts, so $i$ must reject. Every restart by $i$ includes $j$ at quota. Thus $j$ has an unpunished provocation against $i$.

If $i\Bad j$ and $q_j>0$, some positive tight coalition of $j$ excludes $i$. Rejection by $j$ then exposes $i$ to exclusion. What if another player rejects?

\section{The characterization}
Call a semistable vector \emph{attainable} if a stationary equilibrium with deterministic responses satisfies (S), (M), (P) and has these demands.
\begin{theorem}\label{main}
A semistable $q$ is attainable if and only if, for every ordered pair,
\begin{equation}\label{criterion}
 i\Bad j\quad\Longrightarrow\quad
 q_j>0\quad\text{and}\quad
 \exists\,k\notin\{i,j\}\ \text{such that } k\Rj i.
\end{equation}
\end{theorem}
\begin{proof}
\emph{Necessity.} Suppose $i\Bad j$. By Section~3 and (P), $i$ has an unpunished provocation against $j$. This requires $q_j>0$. Choose $D\in\F_j\setminus\F_i$. As $D$ contains $j$, it is positive. The offer must fail by Lemma~\ref{restart}. The rejector cannot be $j$, since $D$ would then occur with positive probability. Let $k$ reject. Every member of $\F_k^+$ must contain $i$. If $q_k=0$, the positive tight coalition $D\cup\{k\}$ still excludes $i$, a contradiction. Hence $\F_k=\F_k^+$ and $k\Rj i$.

\emph{Construction.} At each initiation mix uniformly over the finite set of actions in Lemma~\ref{restart}. When every pending receiver is offered at least quota, accept and select the next receiver in a fixed order if necessary. Otherwise reject, subject to the following exception. When $S=\{i\}$, let responder $j$ accept and select a pending $k\ne j$ if
\[
 d_i>q_i,\qquad d_j<q_j,\qquad d_k<q_k,\qquad k\Rj i\Bad j .
\]
Choose one eligible $k$ by a fixed rule. The next mover rejects because $|S|=2$. This rule uses only the position recorded by Selten.

\emph{Optimality.} Under the exception every restart by $k$ pays $j$ and $i$ their quotas. In every position where a different receiver is underpaid, accepting in any order leads to a restart paying the current mover at most quota. With only the mover underpaid, acceptance implements the deficient share. With no deficit, acceptance earns at least quota. An initiator earns at most quota by passing or after a rejection. Any proposal claiming more forces a deficit, so cannot succeed. These checks apply after every history. No accepting action with another deficit outstanding is effective. With the mover alone underpaid, acceptance is strictly worse. Thus (S) holds at responses. The optimal effective proposals are exactly those used, proving (S) and (M) at initiation.

\emph{Reciprocity.} Immediate rejection by $j$ leaves $i$'s provocation unpunished exactly when $j\Rj i$, since $q_j>0$. The exception requires $i\Bad j$. For each such pair take $k$ from \eqref{criterion}. Then $q_k>0$ by the singleton test. Every tight coalition of $k$ contains $i,j$ since $k\Rj i\Bad j$. In one such coalition let $i$ take the quotas of $j,k$ and ask $j$ first. After $j$ accepts, only $k$ is underpaid. Thus $k$ rejects and the restart includes $i$. With Section~3 this gives both directions exactly for comparable pairs.
\end{proof}

\newpage
\begin{survival}[Selten's converse]
Every stable demand vector is attainable.
\end{survival}
\begin{proof}
Stability rules out strict inclusions, so \eqref{criterion} holds vacuously. Apply Theorem~\ref{main}.
\end{proof}

\begin{remark*}[Multi-step and randomized deviations]
The one-step checks in Theorem~\ref{main} also rule out randomized, history-dependent deviations after any history, including in Section~\ref{examples} and Proposition~\ref{repair}. Fix a deviator $h$. Let $V(x)$ be $h$'s expected receipt under the original profile from position $x$, equal to the terminal share at endpoints. It lies in $[0,v(N)]$. At a move of $h$, each action gives expected next value at most $V(x)$. So does any lottery over actions, including a randomized response. At another player's move the expected next value equals $V(x)$.

From $x_0$, let $X_n$ be the terminal receipt if play ends by step $n$, and zero otherwise. Set $Y_n=X_n$ if play has ended and $Y_n=V(x_n)$ otherwise. Conditioning on successive histories gives $\mathbb E[X_n]\le\mathbb E[Y_n]\le V(x_0)$. Since receipts are nonnegative and infinite plays pay zero, $X_n$ increases to the realized payoff. Monotone convergence bounds its expectation by $V(x_0)$. Thus the constructed strategies are subgame perfect.
\end{remark*}

\section{The smallest counterexamples}
Let $\T^+=\{C:q(C)=v(C)>0\}$. Zero-value tight coalitions still count in every $\F_i$. They are exactly the coalitions consisting entirely of zero-demand players, by nonnegativity and coverage.
\begin{theorem}\label{small}
An attainable but unstable vector requires at least four players. For four players, a semistable vector is attainable and unstable if and only if the following table applies after relabeling $N=\{i,k,j,\ell\}$. In both rows $q_i,q_k,q_j>0$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Case & Fourth demand & Entire family $\T^+$\\
\midrule
I & $q_\ell>0$ & $\{\{j,\ell\},N\}$\\
II & $q_\ell=0$ & $\{\{j,\ell\},\{i,k,j\},N\}$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
Choose $i\Bad j$. By Theorem~\ref{main} there is a third player $k\Rj i$, and $q_j>0$. The singleton test gives $q_i,q_k>0$. Some $D\in\F_j$ excludes $i$ and therefore $k$. Since $v(D)>0$ and singletons have value zero, $D$ needs a fourth player $\ell$.

Suppose there are exactly four players. Now $D=\{j,\ell\}$. We have $\F_k=\F_i$, since $k\Bad i$ would require another player whose tight coalitions all contain $k$. Both remaining players belong to $D$, which excludes $k$. Thus a positive tight coalition containing either $i$ or $k$ must include $i,k,j$ together. The only possibilities for $\T^+$ are drawn from $D$, $H=\{i,k,j\}$ and $N$.

If $q_\ell>0$ and $H$ is tight, then $\ell\Bad j$. But none of $i,k,j$ can have all its tight coalitions containing $\ell$, since all three belong to $H$. This contradicts \eqref{criterion}. Therefore $H$ is absent, and $N$ must occur to cover $i$.

If $q_\ell=0$ and $H$ is absent, then $\F_i=\{N\}$ whereas $\F_\ell$ also contains $\{\ell\}$. This gives $i\Bad\ell$ with $q_\ell=0$, contrary to \eqref{criterion}. Hence $H$ occurs, and adding $\ell$ shows that $N$ occurs too.

Conversely, in Case I the two families of $i,k$ coincide and are properly contained in the equal families of $j,\ell$. In Case II only $i\Bad j$ and $k\Bad j$ occur. Indeed $\{\ell\}$ separates $\ell$ from the other players, and $H$ excludes $\ell$. In each case $i$ and $k$ supply each other's required third player. Theorem~\ref{main} gives the result.
\end{proof}

\newpage
\section{Three games}\label{examples}
Each construction has a player common to all positive coalitions. Thus the one-stage condition holds and monotonicity gives superadditivity on disjoint coalitions. The displayed rules also give zero singleton values and positive grand value.

\subhead{Case I}
Take $N=\{1,2,3,4\}$, $q=(1,1,1,1)$, and set
\[
 v(C)=
 \begin{cases}
 4&C=N,\\
 2&34\subseteq C\subsetneq N,\\
 0&\text{otherwise}.
 \end{cases}
\]
The inequalities $v(C)\le q(C)$ hold, and only $34$ and $N$ are positive and tight. Take $(i,k,j,\ell)=(1,2,3,4)$ in Theorem~\ref{small}. To see the mechanism directly, player~1 offers $(3,0,0,1)$ and asks~3. Rejection by~3 would give positive probability to $34$, excluding~1. Instead, 3 accepts and selects~2. Player~2 rejects and offers $(1,1,1,1)$. Thus both 1 and 3 obtain one. The first response decides who has the initiative after failure.

\subhead{Case II}
Take $q=(1,1,1,0)$. Set $v(C)=3$ if $123\subseteq C$, set $v(C)=1$ if $34\subseteq C$ but $123\not\subseteq C$, and set $v(C)=0$ otherwise. The positive tight coalitions are exactly $34$, $123$ and $N$. All coalitions satisfy coverage and each player belongs to a tight coalition. This gives the second row with the same labels.

\subhead{A continuum in a single game}
Return to the five-player game of Section~1. For $0<t<1$ every quota is positive. Each of $125$ and $345$ has quota sum one. Any proper enlargement has a larger sum, so these are exactly the positive tight coalitions. Players 1 and 2 have identical tight families, as do 3 and 4. Only player~5 belongs to both coalitions. The only strict inclusions are from each of the first four players to~5. Equation~\eqref{criterion} holds by choosing the other member of the same pair.

At $t=0$ both triples remain tight, and every coalition satisfies coverage. Every player belongs to a tight triple, so $q(0)$ is semistable. Each additional member of either triple has positive demand. The only nonempty tight coalition of worth zero is $\{5\}$. Hence
\[
 \F_1=\{125\}\subsetneq\bigl\{\{5\},125,345\bigr\}=\F_5 .
\]
Thus $1\Bad 5$ but $q_5=0$, violating \eqref{criterion}. At $t=1$ the vector $(0,0,0,0,1)$ is stable, as proved below, and hence attainable by Theorem~\ref{main}. The attainable parameters on this segment are exactly $(0,1]$.

To establish uniqueness under stability, let $q$ be any stable vector. Every tight coalition of a positive-demand player has value one and contains~5. Stability therefore requires every positive-demand player to belong to every tight coalition of~5. Some positive tight coalition contains~5 by Lemma~\ref{restart}'s enlargement argument, which uses only semistability. Thus $q(N)=1$. Since $125$ and $345$ each require at least one, all positive demands lie in their intersection $\{5\}$. Conversely $(0,0,0,0,1)$ is stable. Each zero-demand player has a tight singleton and is omitted by at least one of the two tight triples. This also shows directly why stability allows zeros.

\newpage
\section{Two ways to restore the theorem}
\begin{proposition}\label{repair}
In the deterministic-response class, either change below makes attainability equivalent to stability.
\begin{enumerate}
\item Count a provocation under (P) only if every receiver other than the first is offered at least quota.
\item Keep the original (P), but require immediate rejection whenever the current responder is offered less than quota.
\end{enumerate}
\end{proposition}
\begin{proof}
In either case the relevant first responder $j$ must reject. For the first change, accepting would implement a payment below quota by Lemma~\ref{restart}. As $q_j>0$ for any provocation against $j$, the support at $y_j$ contains proposals on all of $\F_j$. Thus an unpunished provocation by $i$ against $j$ requires $\F_j\subseteq\F_i$. Conversely Section~3 constructs such a provocation whenever this inclusion holds for distinct players. Its only deficit is at $j$. Reciprocity is now exactly the absence of strict inclusion.

For existence, use the uniform proposal rule of Theorem~\ref{main} and omit the exceptional response. The same optimality and effectiveness checks apply. If $q$ is stable, the equivalence just proved gives (P) under either change.
\end{proof}

\subhead{Why the tie matters}
In Case I, player~3 earns one both by rejecting and by letting player~2 reject. Only the first choice exposes player~1 to exclusion. The restrictions are meant to select among optimal continuations, yet (S) cannot break this tie because both choices end the proposal. Condition (M) governs the ensuing proposal, and (P) compares the existence of provocations in opposite directions. Neither dictates who rejects. Proposition~\ref{repair}(2) supplies exactly that extra requirement.

\subhead{Attribution and related work}
Selten \cite[pp.~2, 6]{S} credits Wulf Albers with the stable demand concept \cite{A74,A79}. The earlier paper is also dated 1974 \cite{Okada}. We follow Selten's bibliography \cite[p.~40]{S}. The literature also uses \emph{aspirations} and \emph{partnered aspirations} \cite{B,HK}. For related work on bargaining and the proposal-making model see Bennett \cite{B91,B97}.

The question here is whether Selten's three restrictions implement stability. Binmore, Osborne and Rubinstein \cite[p.~203]{BOR} describe the choice of successor and repeat the implication. The connection to partnered aspirations also appears in earlier versions of Morelli and Montero \cite{MM} and Bejan and G\'omez \cite{BG}. Our argument concerns that connection alone. It does not challenge their independent results or address Selten's separate demand-commitment game \cite{DC}.

\subhead{Source of the correction}
The 1981 chapter and 1988 reprint are listed for identification \cite{CH,RP}. The proof step we examine is on p.~34 of the March 1980 working paper \cite{S}. We have not verified whether the two later editions retain it.

The deterministic examples refute the forward assertion even when mixed responses are allowed. The remark following Theorem~\ref{main} also permits the deviator to randomize. A different question is whether randomization \emph{in the prescribed responses} changes the attainable set. Section~\ref{random} shows why the wording of effectiveness matters for that question.

\newpage
\section{Randomized responses}\label{random}
A responder can accept with certainty and still randomize over who moves next. This distinguishes two tests of effectiveness in Selten \cite[pp.~28--29]{S}. Apply each test at the position itself and at every responder position that can follow without rejection, over all possible orders. At the last response both require acceptance with probability one.
\begin{itemize}
\item \emph{Certain acceptance.} The probabilities of the accepting actions sum to one.
\item \emph{Literal equation (24).} A specified accepting successor must receive probability one. The successor can depend on the position.
\end{itemize}
The tests agree for deterministic responses. In both cases (S) concerns the effectiveness of the \emph{successor} of an action. The position at which the action is chosen can itself be ineffective.

\begin{proposition}\label{mixed}
For semistable demands, Theorem~\ref{main} and both repairs in Proposition~\ref{repair} extend to randomized responses under certain acceptance for any number of players, and under literal (24) for at most four. Thus Theorem~\ref{small} holds under either reading without any restriction on responses. Five is the smallest number of players for which the tests can yield different attainable sets.
\end{proposition}
\begin{proof}
Work in either stated range. With at most four players, at most three receivers are pending. After one accepts, at most two remain, so each later mover has only one accepting action. With three pending, the first mover can mix over two successors but this does not change the effectiveness test at either successor.

\emph{Agreement.} If all pending offers meet quota, backward induction makes every accepting action optimal and effective. Hence (S) rules out rejection. If a deficit remains, agreement cannot have positive probability. The last underpaid mover on an accepting path could reject for quota and would otherwise receive strictly less, since all later receivers accept in every order. In particular, no position with a deficit is effective.

\emph{Restarts.} Under certain acceptance Lemma~\ref{restart} applies in full. Under literal (24) with at most four players, every proper positive tight coalition containing the initiator still occurs with positive probability. Its quota offer has at most two receivers, so it is effective and optimal and (M) applies. Only the grand coalition may be missing from the quota offers. It excludes nobody.

We also need to know what happens if the initiator has no effective quota offer. Every agreement, however many restarts precede it, pays quotas to its members. Indeed, the final proposal has no receiver deficit and succeeds surely. Its proposer earns quota by optimality, so coverage forces equality throughout. Starting from $y_k$ with $q_k>0$, player $k$ therefore earns either $q_k$ or zero. Since the expectation is $q_k$, agreement occurs almost surely and every possible final coalition contains $k$. This proves the part of Selten's Lemma~3 \cite[pp.~24--25]{S} needed here, even when $\F_k^+=\{N\}$.

\emph{Reciprocity.} Let $i\Bad j$. The single-deficit offer of Section~3 forces $i$ to reject. Since $q_i>0$, every resulting agreement includes $i$ and therefore $j$, with agreement almost sure. By (P), $i$ has an unpunished provocation against $j$, so $q_j>0$.

Every restart pays $i$ at most quota in expectation. Thus an unpunished offer must pay $i$ quota after each possible rejection and must never exclude $i$. Choose any rejector $k$ reached with positive probability. Every positive tight coalition of $k$ must contain $i$. Otherwise it is proper and (M) gives it positive probability after that rejection, contradicting unpunishedness. Take $D\in\F_j\setminus\F_i$. It is positive and omits $i$, so $k\ne j$. If $q_k=0$, then $D\cup\{k\}$ would be positive and tight and still omit $i$, since $k\ne i$. Thus $q_k>0$ and $k\Rj i$. This proves \eqref{criterion}, and the deterministic construction still proves sufficiency.

\newpage
\emph{Repairs.} Under Proposition~\ref{repair}(1), every accepting action by the provoked $j$ leads to certain agreement at $d_j<q_j$. Under Proposition~\ref{repair}(2), rejection is required directly. Either way $j$ must reject with probability one, so (M) makes exclusion of $i$ via $D$ possible, a contradiction. Stability suffices by the deterministic construction in Proposition~\ref{repair}. Theorem~\ref{small} now gives the same minimum and the same two patterns under both readings.

\emph{Sharpness.} For literal (24), take five players with $v(N)=5$, $v(1234)=4$ and all other worths zero. The game is zero-normalized, monotone and superadditive. All productive coalitions intersect. Give everyone demand one. The only positive tight coalitions are $1234$ and $N$. Thus $5\Bad 1$ but no third player depends on 5. Condition~\eqref{criterion} fails.

Each initiator proposes the unit division of $N$ and asks a fixed other player first. Accept if every pending offer meets quota, choosing the next receiver uniformly when needed. Otherwise reject. A restart pays everyone one. With no deficit, acceptance secures the offered share. If another deficit remains, accepting leads to rejection at the next move and pays one. If only the mover has a deficit, acceptance pays less than one. A proposer who claims more than one must underpay someone. Passing pays one. Thus every prescribed action is optimal.

With $m$ pending, a position is effective exactly when all pending offers meet quota and $m\le2$. For $m\ge3$ no accepting successor has probability above $1/(m-1)$. With no deficit and $m=3$, both accepting actions are effective although the position itself is ineffective. At $m=4$ all three lead to ineffective positions. Thus all accepting choices at a position have the same effectiveness status. Whenever rejection is prescribed, accepting is either ineffective or strictly worse. This proves (S) at responses.

Every productive coalition has at least four members, so no first response is effective. Passes are ineffective too. Thus (S) and (M) impose no constraint at initiation. For any ordered pair $i,j$, transfer $j$'s unit to $i$ in the grand offer and ask $j$ first. Rejection restores the unit split, including $i$. Hence (P) holds. Only $j$ is underpaid, and the rule rejects every offer below the current mover's quota. Even imposing \emph{both} repairs leaves this unstable vector attainable under literal (24). Under certain acceptance it is impossible by \eqref{criterion}.
\end{proof}

\section{Formal verification}\label{lean}
\leanarchive\ Lean 4.37.1 and Mathlib check the deterministic model with real transfers, the characterization, classification, examples and repairs. For history-dependent deviations Lean bounds finite truncations and their supremum. The passage to expected realized payoffs uses monotone convergence as explained after Theorem~\ref{main}. For Proposition~\ref{mixed} Lean works with response supports and probabilities of eventual agreement by coalition. The proof above connects behavioral strategies to these data. Lean checks the reduced equivalences and the five-player calculations. It does not construct a probability space of infinite plays. The archive maps statements to declarations.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.\par}

\end{document}